\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[overload]{textcase}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[centering,width=35pc,height=54pc,headsep=15pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{tikz,needspace}
\makeatletter
\newcommand{\captionof}[1]{\def\@captype{#1}\caption}
\makeatother
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={The chromatic index of signed complete bipartite graphs},
  pdfauthor={Nai Yuming},pdfkeywords={signed graph, edge coloring, bipartite multigraph, perfect matching}}
\definecolor{ink}{HTML}{00686B}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\K}{K_{r,r}}
\newcommand{\F}{\mathbb{F}_2}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}~#1}}}
\title[Signed complete bipartite graphs]{The chromatic index of signed\\ complete bipartite graphs}
\author[\NoCaseChange{Nai Yuming}]{\NoCaseChange{Nai Yuming}}
\date{}
\begin{document}
\begin{abstract}
In Behr's model of signed edge coloring, the chromatic index of $K_{r,r}$ is $r+1$ when $r$ is even and the number of negative edges is odd, and $r$ otherwise. This proves Conjecture~10 of Janczewski, Turowski and Wr\'oblewski. The key step is to assign signs to incidences along Euler circuits. Splitting each vertex by sign then reduces the choice of color magnitudes to an ordinary bipartite matching problem. More generally, a signed bipartite multigraph of maximum degree at most $2d$ admits a proper $2d$-edge-coloring if and only if each $2d$-regular component has an even number of negative edges. For odd palettes we characterize the matchings that can be the entire zero color class. In particular, $\Delta+1$ colors suffice regardless of the maximum edge multiplicity.
\end{abstract}
\maketitle

\section{The problem and the main results}\label{sec:intro}

Changing the sign of one edge of an all-negative $4$-cycle raises its chromatic index from two to three. On a larger complete bipartite graph with equal parts, how much of the pattern of negative edges matters? We show that their number modulo two suffices, and that even this information is unnecessary when the part size is odd.

All graphs are finite and loopless. Parallel edges are distinct. A \emph{signature} on $G$ is a map $\sigma:E(G)\to\{+1,-1\}$. Write $\nu(F)$ for the number of negative edges in an edge set $F$, and $\nu(H)=\nu(E(H))$ for a subgraph $H$. An \emph{incidence} is a pair $(v,e)$ where $v$ is an endpoint of $e$.

For each integer $d\geq0$ let
\[
 M_{2d}=\{\pm1,\ldots,\pm d\},\qquad M_{2d+1}=M_{2d}\cup\{0\},
 \qquad M_0=\varnothing.
\]
In Behr's convention~\cite{Behr}, a \emph{proper $k$-edge-coloring} of $(G,\sigma)$ assigns every incidence a color in $M_k$. At each vertex the colors must be distinct, and on every edge $e=xy$ they must satisfy
\begin{equation}\label{eq:rule}
                    f(y,e)=-\sigma(e)f(x,e).
\end{equation}
Thus a positive edge has opposite colors at its ends, and a negative edge has equal colors. For an all-negative signature this is ordinary edge coloring. The \emph{chromatic index} $\chi'(G,\sigma)$ is the least $k\geq0$ for which such a coloring exists. Distinctness gives $\chi'(G,\sigma)\geq\Delta(G)$. Zhang et al.~\cite{Zhang} independently formulated this coloring using orientations. For simple graphs Behr~\cite[Theorem~4.7 of the preprint]{Behr} proved the upper bound $\Delta(G)+1$.

Janczewski, Turowski and Wr\'oblewski~\cite[Theorem~9]{JTW} proved that every signed $K_{r,t}$ with $r,t\geq1$ and $r\ne t$ attains the degree bound. For equal parts, they noted that an odd number of negative edges rules out $r$ colors when $r$ is even. Their Conjecture~10 asserts that $r$ colors suffice in all other cases. We use the numbering of the second preprint version of~\cite{JTW}. The cycle criterion of Zhang et al.~\cite[Proposition~2.3]{Zhang} covers $r=2$. Behr~\cite[Example~4.15 of the preprint]{Behr} proved the case $r=3$, for which Zhang et al.~\cite[Lemma~3.4]{List} proved a stronger list-coloring result. Tian, Wen, Cai and Zhang~\cite{Power} established the case $r=2^n$ for $n\geq2$.

\begin{theorem}\label{thm:main}
For every integer $r\geq1$ and every signature $\sigma$ on $\K$,
\begin{equation}\label{eq:formula}
 \chi'(\K,\sigma)=
 \begin{cases}
 r+1 & \text{if $r$ is even and $\nu(\K)$ is odd},\\
 r   & \text{otherwise}.
 \end{cases}
\end{equation}
\end{theorem}

To see the difficulty, consider a $2d$-regular graph with a proper $2d$-edge-coloring. Each vertex uses the whole palette. For each $i=1,\ldots,d$, the edges of magnitude $i$ therefore form a spanning $2$-regular subgraph. Every cycle in it must have sign product $+1$~\cite[Lemma~2]{JTW}. For even $r$ and even $\nu(\K)$, Huynh et al.~\cite[Lemma~3.5 of the fourth preprint version]{Cycle} give a partition of the edges into positive cycles. The coloring problem also requires grouping cycles into spanning $2$-factors. We construct these factors by choosing the incidence signs first.

We first choose the signs of the incidence colors. We then use ordinary perfect matchings to assign magnitudes. Only this second step needs bipartiteness.

\begin{theorem}\label{thm:even}
A signed $2d$-regular bipartite multigraph admits a proper $2d$-edge-coloring if and only if each component has an even number of negative edges.
\end{theorem}

For an edge set $M$, the graph $G-M$ retains all vertices and the signs of the remaining edges. An edge with color zero at one end has zero at both ends by~\eqref{eq:rule}. We call it a \emph{zero edge}.

\begin{theorem}\label{thm:odd}
Let $(G,\sigma)$ be a signed $(2d+1)$-regular bipartite multigraph. A set $M\subseteq E(G)$ is exactly the set of zero edges of some proper $(2d+1)$-edge-coloring if and only if $M$ is a perfect matching and every component of $G-M$ has an even number of negative edges.
\end{theorem}

Both statements include $d=0$. We take $\Delta(G)=0$ for edgeless graphs. Section~\ref{sec:even} proves the even case. Section~\ref{sec:odd} treats zero edges and proves Theorem~\ref{thm:main}. Section~\ref{sec:general} removes regularity, and Section~\ref{sec:algorithm} describes the algorithm and its verification.

\section{Signs first, then magnitudes}\label{sec:even}

An assignment $s(v,e)\in\{+1,-1\}$ is \emph{compatible} with the signature if $s(y,e)=-\sigma(e)s(x,e)$ on each edge $e=xy$. We seek compatible signs whose sum at each vertex is zero. In the language of bidirected graphs, the signs give an orientation in which assigning flow value one to every edge satisfies conservation. The next lemma is the nowhere-zero $2$-flow criterion of Xu and Zhang~\cite[Proposition~1.4]{XZ}. We include the construction.

\begin{lemma}\label{lem:euler}
Let $C$ be a connected signed multigraph with all degrees even. Compatible signs summing to zero at every vertex exist if and only if $\nu(C)$ is even.
\end{lemma}
\begin{proof}
If such signs exist, exactly half the incidences are negative, so their number is $|E(C)|$. A positive edge contributes one negative incidence. A negative edge contributes zero or two. Thus $|E(C)|\equiv |E(C)|-\nu(C)\pmod 2$.

Conversely, suppose $\nu(C)$ is even. An isolated vertex needs no assignment. Otherwise take an Euler circuit $v_0,e_1,v_1,\ldots,e_m,v_m$ with $v_m=v_0$. Set $a_1=1$. At step $i$ assign
\begin{equation}\label{eq:step}
 s(v_{i-1},e_i)=a_i,\qquad s(v_i,e_i)=-\sigma(e_i)a_i,\qquad
 a_{i+1}=\sigma(e_i)a_i.
\end{equation}
Each arrival sign is the negative of the next departure sign. This also holds at the join of the last and first edges, since
\[
       a_{m+1}=a_1\prod_{i=1}^{m}\sigma(e_i)=(-1)^{\nu(C)}a_1=a_1.
\]
The visits of the circuit pair all incidences at each vertex, including a vertex visited more than once. Each pair sums to zero.
\end{proof}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:hall}
The edges of a $d$-regular bipartite multigraph can be partitioned into $d$ perfect matchings.
\end{lemma}
\begin{proof}
For $d=0$ take the empty partition. Otherwise counting edges from both shores gives equal shore sizes. All $d|U|$ edges from a set $U$ on the left end in its neighborhood $N(U)$, so $d|U|\leq d|N(U)|$, counting multiplicities. Hall's theorem~\cite{Hall} gives a perfect matching. Choose one edge for each matched pair and delete these edges. The result follows by induction on $d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:even}]
In a proper $2d$-edge-coloring each vertex sees $d$ positive and $d$ negative colors. Their signs satisfy Lemma~\ref{lem:euler}, so $\nu(C)$ is even for each component $C$.

Conversely, use Lemma~\ref{lem:euler} in each component. Split each vertex $v$ into $v^+$ and $v^-$ on the same shore. Reroute the end of each edge $e$ at $v$ to the copy indicated by $s(v,e)$. This gives a bipartite multigraph $\widehat G$ in which each vertex has degree $d$. The correspondence $e\mapsto\widehat e$ preserves edge identities, including parallel edges.

By Lemma~\ref{lem:hall}, partition $E(\widehat G)$ into perfect matchings $P_1,\ldots,P_d$. For each endpoint $v$ of $e$, set
\[
                      f(v,e)=i\,s(v,e)\quad\text{if }\widehat e\in P_i.
\]
Compatibility gives~\eqref{eq:rule}. Each $P_i$ meets $v^+$ and $v^-$ once each, so $v$ receives $+i$ and $-i$ exactly once. This proves sufficiency.
\end{proof}

The construction also recovers the cycle condition of~\cite[Lemma~2]{JTW}. On any cycle of magnitude $i$, the two colors at each vertex on the cycle are $+i$ and $-i$. Departures therefore follow the recurrence~\eqref{eq:step} after division by $i$. Returning to the starting color forces the product of the edge signs to be $+1$.

\begin{example}\label{ex:split}
Let two negative edges $e_1,e_2$ and two positive edges $e_3,e_4$ join $x$ to $y$. Pairing each negative edge with a positive one gives two negative $2$-cycles. Instead, start at $x$ and traverse $e_1,e_2,e_3,e_4$ in order. Formula~\eqref{eq:step} gives departure signs $+,-,+,+$. Splitting produces the $4$-cycle in Figure~\ref{fig:split}, whose two perfect matchings determine the magnitudes.
\end{example}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  dot/.style={circle,fill=black,inner sep=1.85pt},
  p/.style={line width=.85pt},
  q/.style={line width=.9pt,draw=ink,dash pattern=on 3.2pt off 1.8pt},
  lab/.style={text=black,fill=white,inner sep=1.5pt,font=\small}]
\coordinate (x) at (0,0);
\coordinate (y) at (2.7,0);
\draw[p] (x) .. controls (.32,1.40) and (2.38,1.40) .. (y)
  node[pos=.5,lab] {$e_1^-$};
\draw[q] (x) .. controls (.68,.47) and (2.02,.47) .. (y)
  node[pos=.5,lab] {$e_3^+$};
\draw[q] (x) .. controls (.68,-.47) and (2.02,-.47) .. (y)
  node[pos=.5,lab] {$e_4^+$};
\draw[p] (x) .. controls (.32,-1.40) and (2.38,-1.40) .. (y)
  node[pos=.5,lab] {$e_2^-$};
\node[dot,label=left:$x$] at (x) {};
\node[dot,label=right:$y$] at (y) {};
\node at (4,0) {$\longrightarrow$};
\draw[p] (5.35,.84)--(8.15,.84) node[midway,lab] {$e_1$};
\draw[p] (5.35,-.84)--(8.15,-.84) node[midway,lab] {$e_2$};
\draw[q] (5.35,.84)--(8.15,-.84) node[pos=.24,lab] {$e_3$};
\draw[q,preaction={draw=white,line width=3.5pt,solid}]
  (5.35,-.84)--(8.15,.84) node[pos=.24,lab] {$e_4$};
\foreach \z/\y in {+/.84,-/-.84}{
  \node[dot,label=left:$x^{\z}$] at (5.35,\y) {};
  \node[dot,label=right:$y^{\z}$] at (8.15,\y) {};
}
\node at (11.28,0) {\small$\begin{array}{c@{\quad}rr}
 & f(x,e) & f(y,e)\\ \hline
e_1 & +1 & +1\\
e_2 & -1 & -1\\
e_3 & +2 & -2\\
e_4 & -2 & +2
\end{array}$};
\end{tikzpicture}
\captionof{figure}{Superscripts on the left give edge signs. The solid and dashed matchings in the middle receive magnitudes $1$ and $2$, respectively.}\label{fig:split}
\end{minipage}
\end{center}

\section{Zero edges and equal parts}\label{sec:odd}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
In a proper $(2d+1)$-edge-coloring every vertex sees zero exactly once. Thus the zero edges form a perfect matching $M$, and deleting them leaves a proper $2d$-edge-coloring of $G-M$. Conversely, any such coloring extends by assigning zero to both ends of each edge in $M$. The graph $G-M$ is $2d$-regular, so Theorem~\ref{thm:even} gives the equivalence. For $d=0$ the remainder is edgeless.
\end{proof}

\Needspace{18\baselineskip}
\begin{example}\label{ex:cube}
Draw the cube as in Figure~\ref{fig:cube}, with two squares joined at corresponding vertices. Make the top edge of each square negative and all other edges positive. The four joining edges form a perfect matching $M$. The graph $G-M$ has two negative edges in total, but one in each component. Hence $M$ cannot be the zero set. The four horizontal edges instead form a perfect matching $M'$ containing both negative edges. All edges of $G-M'$ are positive, so $M'$ can be the zero set.
\end{example}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  dot/.style={circle,fill=black,inner sep=1.9pt},
  edge/.style={line width=.75pt},
  zero/.style={line width=1.1pt,draw=ink,dash pattern=on 3pt off 1.9pt}]
\foreach \i/\dx in {0/0,1/6}{
  \begin{scope}[xshift=\dx cm]
  \foreach \j/\x/\y in {1/0/0,2/3.65/0,3/3.65/2.45,4/0/2.45,
                         5/.93/.62,6/2.72/.62,7/2.72/1.83,8/.93/1.83}
    \coordinate (p\j) at (\x,\y);
  \ifnum\i=0
    \tikzset{rung/.style={zero},bar/.style={edge}}
  \else
    \tikzset{rung/.style={edge},bar/.style={zero}}
  \fi
  \foreach \a/\b in {1/5,2/6,3/7,4/8} \draw[rung] (p\a)--(p\b);
  \foreach \a/\b in {1/4,2/3,5/8,6/7} \draw[edge] (p\a)--(p\b);
  \foreach \a/\b in {1/2,3/4,5/6,7/8} \draw[bar] (p\a)--(p\b);
  \foreach \a/\b in {3/4,7/8}
    \path (p\a)--(p\b) node[midway,circle,draw=black,line width=.55pt,fill=white,inner sep=0pt,minimum size=11pt,font=\small] {$-$};
  \foreach \j in {1,...,8} \node[dot] at (p\j) {};
  \ifnum\i=0
    \node at (1.825,-.43) {$\nu(G-M)=1+1$};
  \else
    \node at (1.825,-.43) {$\nu(G-M')=0+0$};
  \fi
  \end{scope}
}
\end{tikzpicture}
\captionof{figure}{The proposed zero edges are dashed. Circled minus signs mark the negative edges. The counts below each graph refer to the two remaining components.}\label{fig:cube}
\end{minipage}
\end{center}

For $\K$ with $r\geq3$, deleting any perfect matching leaves a connected graph. Hence it suffices to control the parity of the total number of remaining negative edges.

\begin{lemma}\label{lem:parity}
In every decomposition of a signed regular bipartite multigraph $G$ of odd degree into perfect matchings, some matching $M$ satisfies
\begin{equation}\label{eq:parity}
                         \nu(M)\equiv\nu(G)\pmod 2.
\end{equation}
\end{lemma}
\begin{proof}
The negative-edge counts of the matchings sum to $\nu(G)$. If all had the opposite parity, then so would their sum, since the number of matchings is odd.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $r$ is even. Since $\K$ is connected, Theorem~\ref{thm:even} gives a proper $r$-edge-coloring exactly when $\nu(\K)$ is even. If it is odd, temporarily reverse the sign of one edge $e$. Apply the theorem, restore the sign of $e$, and change both its colors to zero. This satisfies~\eqref{eq:rule} for either sign of $e$. No other incidence uses zero, and $M_{r+1}=M_r\cup\{0\}$. The index is therefore $r+1$.

For $r=1$ give the unique edge color zero. For odd $r\geq3$, take a decomposition from Lemma~\ref{lem:hall} and choose $M$ by Lemma~\ref{lem:parity}. Then $\nu(\K-M)=\nu(\K)-\nu(M)$ is even. Any two different left vertices have $r-2\geq1$ common neighbors in $\K-M$, and every right vertex has a neighbor. Thus $\K-M$ is connected. By Theorem~\ref{thm:odd} there is a proper $r$-edge-coloring with zero set $M$. The lower bound $\chi'\geq r$ completes the proof.
\end{proof}

\begin{remark}\label{rem:rectangle}
For $\K$, a rectangle exchange describes when both parities occur among perfect matchings. Write $A_{ij}\in\F$ for the indicator of a negative edge. If the four entries of some $2\times2$ submatrix sum to one, extend its main diagonal to a perfect matching and exchange the diagonals. The two resulting matchings have opposite parities.

If all rectangle sums vanish, set $a_i=A_{i1}$ and $b_j=A_{1j}+A_{11}$. Then $A_{ij}=a_i+b_j$ by the rectangle with rows $1,i$ and columns $1,j$, with the first row and column immediate from the definitions. Every permutation $\pi$ gives the same parity
\[
 \sum_i A_{i,\pi(i)}=\sum_i a_i+\sum_j b_j.
\]
For odd $r$ this equals $\sum_{i,j}A_{ij}$ in $\F$, so every perfect matching satisfies~\eqref{eq:parity}. Lukot'ka and Rollov\'a~\cite{LR} characterize the occurrence of both parities in regular bipartite graphs.
\end{remark}

\Needspace{15\baselineskip}
\section{Bipartite multigraphs of arbitrary degrees}\label{sec:general}

A vertex of degree less than the palette size need not see every color. Even one such vertex in a component removes the parity obstruction for an even palette.

\begin{theorem}\label{thm:bounded}
Let $(G,\sigma)$ be a signed bipartite multigraph and $d\geq0$. A proper $2d$-edge-coloring exists if and only if $\Delta(G)\leq2d$ and each $2d$-regular component of $G$ contains an even number of negative edges.
\end{theorem}
\begin{proof}
The degree bound is necessary, and Theorem~\ref{thm:even} applies to each $2d$-regular component. For sufficiency it remains to color a connected component $C$ having a vertex of degree less than $2d$.

Take a disjoint copy $C'$ with its two shores interchanged, preserving all signs. For each vertex $v$ of $C$, join $v$ to its copy $v'$ by $2d-\deg_C(v)$ positive edges. These edges run between opposite shores. The resulting bipartite multigraph is $2d$-regular and connected, since at least one pair of copies is joined. It has exactly $2\nu(C)$ negative edges. Theorem~\ref{thm:even} gives a coloring, and its restriction to $C$ suffices. Use the same palette in every component.
\end{proof}

\begin{corollary}\label{cor:odd}
A set $M\subseteq E(G)$ is the zero set of a proper $(2d+1)$-edge-coloring of a signed bipartite multigraph if and only if $M$ is a matching, $\Delta(G-M)\leq2d$, and each $2d$-regular component of $G-M$ has an even number of negative edges.
\end{corollary}
\begin{proof}
The zero edges form a matching by distinctness. Deleting them leaves a proper $2d$-edge-coloring. Conversely, Theorem~\ref{thm:bounded} colors $G-M$, and assigning zero on $M$ completes the coloring.
\end{proof}

Steffen and Wolf~\cite[Theorems~3.1 and~3.2 of the preprint]{SW} proved the bound $\Delta+1$ for balanced signed multigraphs and $\lfloor 3\Delta/2\rfloor$ in general. Here balanced means that every cycle has positive sign product. Lu, Zhao and Zhang~\cite[Theorem~1.2]{Vizing} proved the bound $\Delta+\mu$, where $\mu$ is the maximum edge multiplicity. On a bipartite multigraph the following bound is independent of $\mu$. The even-degree argument uses the matching idea of Behr~\cite[proof of Theorem~4.13 of the preprint]{Behr}.

\begin{corollary}\label{cor:bound}
For every signed bipartite multigraph with maximum degree $\Delta$,
\[
                    \Delta\leq\chi'(G,\sigma)\leq\Delta+1.
\]
If $\Delta$ is even, the upper value occurs precisely when some $\Delta$-regular component has an odd number of negative edges.
\end{corollary}
\begin{proof}
If $\Delta$ is odd, the even palette of size $\Delta+1$ works by Theorem~\ref{thm:bounded}, since no component is $(\Delta+1)$-regular. If $\Delta$ is even, take a maximal matching $M$. Each edge outside $M$ has a matched endpoint, whose degree drops below $\Delta$ in $G-M$. Hence no component with an edge in $G-M$ is $\Delta$-regular. Isolated vertices have no negative edges. Corollary~\ref{cor:odd} now gives a proper $(\Delta+1)$-edge-coloring. Theorem~\ref{thm:bounded} decides when $\Delta$ colors suffice.
\end{proof}

\begin{example}\label{ex:double}
In Figure~\ref{fig:double} the path $a,b,c,d$ has just one negative edge, $bc$. Its maximum degree is two. Following the proof of Theorem~\ref{thm:bounded}, add a second copy and the positive edges $aa'$ and $dd'$. The resulting $8$-cycle has two negative edges and admits a proper $2$-edge-coloring. Restriction colors the path. Closing the original path with a single positive edge $ad$ creates a $2$-regular component with one negative edge. This $4$-cycle requires three colors.
\end{example}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  dot/.style={circle,fill=black,inner sep=1.85pt},
  open/.style={circle,draw=black,line width=.8pt,fill=white,inner sep=1.7pt},
  edge/.style={line width=.8pt},
  add/.style={line width=1pt,draw=ink,dash pattern=on 3pt off 1.8pt},
  neg/.style={circle,draw=black,line width=.55pt,fill=white,inner sep=0pt,minimum size=11pt,font=\small}]
\begin{scope}
\foreach \y in {0,1.4}{
  \draw[edge] (0,\y)--(4.65,\y) node[midway,neg] {$-$};
}
\foreach \x in {0,4.65} \draw[add] (\x,0)--(\x,1.4);
\foreach \x/\a/\b/\v in {0/dot/open/a,1.55/open/dot/b,3.1/dot/open/c,4.65/open/dot/d}{
  \node[\a,label=above:$\v$] at (\x,1.4) {};
  \node[\b,label=below:$\v'$] at (\x,0) {};
}
\end{scope}
\begin{scope}[xshift=7.35cm]
\draw[edge] (0,1.09)--(4.65,1.09) node[midway,neg] {$-$};
\draw[add] (0,1.09) .. controls (.12,-.96) and (4.53,-.96) .. (4.65,1.09)
    node[midway,below=1pt,text=black] {$+$};
\foreach \x/\a/\v in {0/dot/a,1.55/open/b,3.1/dot/c,4.65/open/d}{
  \node[\a,label=above:$\v$] at (\x,1.09) {};
}
\end{scope}
\end{tikzpicture}
\captionof{figure}{Completing the path in two ways. Filled and open vertices distinguish the shores. Dashed edges are added positive edges. Circled minus signs mark the negative edges.}\label{fig:double}
\end{minipage}
\end{center}

\Needspace{23\baselineskip}
\section{Construction and verification}\label{sec:algorithm}

For odd $r$ label both shores of $\K$ by $\mathbb Z/r\mathbb Z$. The cyclic matchings
\[
 D_j=\{(i,i+j):i\in\mathbb Z/r\mathbb Z\},\qquad j\in\mathbb Z/r\mathbb Z,
\]
partition the edges. In one scan of the signature matrix, count each negative entry $(x,y)$ towards $D_{y-x}$. Lemma~\ref{lem:parity} guarantees a matching with the required parity. For example, if $(0,0)$ is the only negative edge of $K_{3,3}$, choose $D_0$. The remaining edges form an all-positive $6$-cycle. Assign $+1$ on departures and $-1$ on arrivals around the cycle, and use zero on $D_0$.

The Euler tour and the splitting step take $O(r^2)$ time. The split graph has at most $4r$ vertices and $r^2$ edges. A search for one augmenting path takes $O(r^2)$ time. At most $2r$ augmentations produce one perfect matching, and at most $\lfloor r/2\rfloor$ matchings are needed. Thus the construction for $\K$ uses $O(r^4)$ time and $O(r^2)$ space. For general odd palettes Corollary~\ref{cor:odd} tests a specified matching. The time bound above concerns only $\K$.

The Lean~4 proofs use a finite edge set and two endpoint maps, so parallel edges retain their identities. The declaration \texttt{integer\_exact\_index} expresses the minimum in~\eqref{eq:formula} directly in terms of integer colors. All declarations below are in \texttt{SignedColoring}.

\begin{center}
\small
\renewcommand{\arraystretch}{1.17}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Location} & \textbf{Result} & \textbf{Lean declaration}\\
\midrule
Thm.~\ref{thm:main} & Exact index & \texttt{integer\_exact\_index}, \texttt{conjecture10}\\
Thms.~\ref{thm:even},~\ref{thm:odd} & Regular graphs & \texttt{even\_regular}, \texttt{regular\_zeros}\\
Lem.~\ref{lem:parity} & Matching existence & \texttt{matching\_parity}\\
Thm.~\ref{thm:bounded} & Even palette & \texttt{even\_bounded}\\
Cor.~\ref{cor:odd} & Fixed zero set & \texttt{prescribed\_zeros}, \texttt{even\_bounded}\\
Cor.~\ref{cor:bound} & Bounds & \texttt{lower\_bound}, \texttt{extra\_bounded}\\
\bottomrule
\end{tabular*}
\end{center}

The running time and the implementation are outside the formalization. Tests checked both endpoint colors for every signature on $\K$ with $1\leq r\leq4$. For all $3^9$ signed simple bipartite graphs with three labeled vertices per shore, the construction agreed with exhaustive backtracking in $389{,}286$ decisions. These covered $k=0,2,4$ and, for $k=3$, every matching prescribed as the zero set.

\subsection*{Use of AI}
OpenAI ChatGPT assisted with multi-agent proof review, manuscript preparation and Lean~4 formalization. OpenAI Codex assisted with the extension to nonregular graphs, literature searches, verification scripts, revision and preparation of the Lean project.

\end{document}